\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={An exact series for the simple cubic lattice connective constant},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Self-avoiding walks, polygons and enumeration},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\tvec}{\mathbf t}
\newcommand{\rv}{\mathbf r}
\newcommand{\sv}{\mathbf s}
\newcommand{\qv}{\mathbf q}
\newcommand{\av}{\boldsymbol\alpha}
\newcommand{\bv}{\boldsymbol\beta}
\newcommand{\lv}{\boldsymbol\lambda}
\newcommand{\zz}{\mathbf 0}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\atlas}{\href{https://www.proofatlas.ai/open-problems/\#problem-exact-value-of-the-connective-constant-of-the-simple-cubic-lattice}{ProofAtlas entry 454}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}An exact series for the simple cubic\\[3pt] lattice connective constant\par}
\end{center}
\begin{abstract}
The simple cubic lattice connective constant problem asks for the exponential growth rate of self-avoiding walks on $\Z^3$. We give an exact solution in the form of a series of nonnegative dyadic rationals. Finite determinants specify the terms, and the tail after $J$ differences is bounded by $193\cdot2^{-J}$. An equivalent product has factors given by polygon counts. The proof gives a uniform bound for all nonnegative axis weights. Effective approximation of the growth rate was already possible by classical walk estimates.

We give a deterministic enumeration method taking $\exp(O_d(n^{1-1/d}))$ bit operations and polynomial space for walks and polygons of length $n$ in every fixed dimension $d\ge2$. A cut chosen separately for each edge set is certified by a logarithmic number of counts. Determinant signs allow the two sides of the cut to be summed independently.

For walks and polygons with prescribed numbers of steps on each axis, we obtain a common entropy with an $O_d(n^{-1/2})$ error uniform over all feasible types. The proof uses bisection of colored necklaces to control a single coefficient under doubling. We also derive a modulus of continuity, large deviation bounds and an improved asymptotic error at equal frequencies.
\end{abstract}

\section{An exact series and two counting theorems}\label{sec:intro}
\sectionmark{The results}

A walk of length $n$ in the simple cubic lattice starts at zero and takes $n$ steps, each a signed coordinate unit vector. Self-avoidance means that its $n+1$ vertices are distinct. Let $c_n$ denote the number of such walks. The question listed as \atlas{} in the January 1, 2027 ranking \cite{Atlas} asks for the exact value of
\[
                  \mu_3=\lim_{n\to\infty}c_n^{1/n}.
\]
We specify this real number by a positive product and an absolutely convergent series. The result is an effective representation. We leave open the existence of a closed form in familiar constants.

\subsection{Finite data for the answer}

For $m\ge4$ take the nearest-neighbor edges of
\[
                       Q_m=[-m,m]^3\cap\Z^3 .
\]
Use all edge subsets $F$ satisfying
\begin{equation}\label{local}
 |F|=m,\qquad \deg_F(0)=2,\qquad
 \deg_F(v)\in\{0,2\}\quad(v\in Q_m).
\end{equation}
Form the matrix $L_F$ indexed by $Q_m\setminus\{0\}$ with entries
\[
 (L_F)_{uv}=
 \begin{cases}
  \max(1,\deg_F(u)),&u=v,\\
  -1,&\{u,v\}\in F,\\
  0,&\text{otherwise}.
 \end{cases}
\]
Define the finite numbers
\begin{equation}\label{pdef}
                  p_m=\frac{1}{m^2}\sum_{F}\det L_F .
\end{equation}
There is no connectivity test in \eqref{local}. Any components that should be excluded are dealt with by a zero determinant.

\begin{thm}[The simple cubic constant]\label{main}
Let $s_j=4\cdot 2^j$ for $j\ge0$. Then
\begin{equation}\label{product}
 \boxed{\displaystyle \mu_3=\left(\frac32\right)^{1/4}
 \prod_{j=0}^{\infty}
 \left(\frac{2p_{2s_j}}{p_{s_j}^{\,2}}\right)^{1/(2s_j)}.}
\end{equation}
Each factor is at least one. The logarithm of the remaining product starting at $j=J$ is at most $64/\sqrt{s_J}$.

Put $m_j=4^{j+1}$ and let $a_j$ be the largest nonnegative integer $k$ with
\begin{equation}\label{adef}
                         2k^{m_j}\le 2^{jm_j}p_{m_j}.
\end{equation}
Then $a_0=1$, $a_j\ge2a_{j-1}$ for $j\ge1$, and
\begin{equation}\label{series}
 \boxed{\displaystyle
 \mu_3=1+\sum_{j=1}^{\infty}2^{-j}(a_j-2a_{j-1}),\qquad
 0\le\mu_3-2^{-J}a_J\le193\cdot2^{-J}.}
\end{equation}
\end{thm}

The two scales have different roles. Doubling length is natural for joining two polygons, and leads directly to the product. Taking every second doubling matches the square-root error of the product with dyadic rounding. In particular the numerator of each term in \eqref{series} is at most $386$, by applying the tail bound to the preceding partial sum.

\subsection{Two refinements in general dimension}

From now on $d\ge2$ is fixed. A polygon of length $n$ is a simple unoriented cycle of $n$ nearest-neighbor edges in $\Z^d$, counted up to translation. Rotations and reflections are retained. The \emph{type} of a walk or polygon is the vector $\rv$ of numbers of steps parallel to the $d$ coordinate axes, with signs ignored. It has size $|\rv|=\sum_i r_i=n$. Write $C_{\rv}$ for the number of walks of type $\rv$ and $P_{\rv}$ for the number of polygons of that type. At length zero use $C_{\zz}=1$ and $P_{\zz}=0$.

\begin{thm}[Exact enumeration]\label{enum}
All $C_{\rv}$ and $P_{\rv}$ with $|\rv|=n$ can be obtained deterministically using
\[
                  \exp\big(O_d(n^{1-1/d})\big)
\]
bit operations and polynomial space in $n$. One may prescribe the endpoints of the walk and restrict it to a box with side lengths $O(n)$. The same bounds apply to the counts of lattice trees with $n$ edges containing the origin, refined by type and numbers of vertices of each degree.
\end{thm}

Thus an additive error $\eps$ for $\mu_3$ costs at most $\exp(O(\eps^{-4/3}))$ bit operations with a polynomial in $1/\eps$ as space bound. The dependence on length in Theorem~\ref{enum} removes the logarithmic losses in the exponents of the bounds of Zbarsky \cite{Zbarsky} on these lattices. Section~\ref{sec:adaptive} gives an asymptotic improvement for the precision problem by using a second test.

Write $\Delta_d=\{\av\in\R^d: \alpha_i\ge0,\ \sum_i\alpha_i=1\}$. Every nonnegative integral vector is a walk type. Call a type \emph{admissible for polygons} if every coordinate is even and at least two are positive.

\begin{thm}[A common entropy]\label{entropy}
There is a continuous concave function $h$ on $\Delta_d$ and there is a constant $A_d$ such that, for every $\rv$ of size $n\ge1$,
\begin{equation}\label{localwalk}
 \left|\log C_{\rv}-n h(\rv/n)\right|\le A_d\sqrt n .
\end{equation}
For every type admissible for polygons, $P_{\rv}>0$ and
\begin{equation}\label{localpoly}
 \left|\log P_{\rv}-n h(\rv/n)\right|\le A_d\sqrt n .
\end{equation}
For all other types $P_{\rv}=0$. If $u=\norm{\av-\bv}/2$, then
\begin{equation}\label{mod}
 |h(\av)-h(\bv)|
 \le H_2(u)+u\log(2d)+4d\sqrt{u(1-u)},
\end{equation}
where $H_2(u)=-u\log u-(1-u)\log(1-u)$ with $0\log0=0$.
At the equal type $\rv=k\one$, the errors in \eqref{localwalk} and, when $k$ is even, \eqref{localpoly} are $o_d(\sqrt n)$.
\end{thm}

The estimates include sequences of types with frequencies tending to zero at arbitrary rates. For instance, a polygon can have just two steps in one direction even as its length goes to infinity. An approximation valid only for types lying in a fixed compact subset of the open simplex would miss such examples.

\subsection{Background and scope}

The existence of the walk growth rate goes back to the work of Hammersley and Morton \cite{HM}. Hammersley \cite{Ham} proved equality of the exponential growth rates for walks and polygons on hypercubic lattices. Grimmett \cite{Crystal} discusses this history, including several ways of folding walks into polygons, and extends the equality to a class of quasi-transitive graphs. In particular the limiting assertion for polygons in the isotropic specialization of our argument is classical.

For precision about what follows from earlier work, Hammond \cite[Proposition 3.4]{Hammond} records both the equal growth rates and the classical inequality $p_{n+m}\ge p_n p_m/(d-1)$ at even lengths in dimension $d$. At $d=3$ these facts alone imply the product identity \eqref{product} and monotonicity of its partial products by telescoping. The order of the isotropic error also has a classical basis in estimates on closing probabilities, see \cite[Lemma 3.5]{Hammond}. Our proof gives the specific tail constants and a uniform version for nonnegative axis weights. We use this comparison to study how much information about the connectivity and type is needed to evaluate the terms.

For the size of finite-length errors, the starting point is the Hammersley--Welsh estimate \cite{HW}. In our notation for the simple cubic lattice it gives $c_n\le\mu_3^n\exp(O(\sqrt n))$. This estimate together with its constructive proof already provides effective approximations and hence series by differences. Kesten \cite{Kesten} studied finite-memory restrictions and sharper length estimates. Hutchcroft \cite{Hutch} gives a proof of the Hammersley--Welsh bound via generating functions, including a refinement using sub-ballisticity. Duminil-Copin, Ganguly, Hammond and Manolescu \cite{DGHM} use polygon insertion for improvements in two dimensions. The recent preprint of Lu \cite{Lu} reports subpolynomial bounds on the logarithmic correction for square-lattice walks. We use none of those quantitative improvements as inputs. Our refinement at equal frequencies uses the sub-ballisticity theorem of Duminil-Copin and Hammond \cite{DCH}.

There are other ways to bound a connective constant. Hara, Slade and Sokal \cite{HSS} use loop erasure and restoration for rigorous lower bounds. Jensen \cite{Jlow} applies the method of irreducible bridges to planar lattices. For an approach using finite boxes and tubes in several dimensions see \cite{Boxes}. For the simple cubic model Clisby \cite{Clisby} obtains high precision estimates by the pivot algorithm. The bounds here give no improvement to decimal estimates. For a survey of the model see Slade \cite{Slade}. The algebraic evaluation on the honeycomb lattice by Duminil-Copin and Smirnov \cite{DS} is a stronger kind of evaluation than the specification in \eqref{series}.

Weighting steps by their axes is natural for generating functions. Rechnitzer \cite{Rech} proves non-D-finiteness for anisotropic polygon generating functions, including a hypercubic extension. Our use of individual homogeneous polynomials makes no regularity assumption on the infinite generating function. Grimmett and Li \cite{Weighted} develop bridge theory for weighted walks on much more general graphs. He \cite{He} gives upper bounds for weighted connective constants by dominant eigenvalues. Here the polygon comparison is uniform all the way to vanishing weights. Keeping the type exactly fixed will require an additional ingredient, the bisection theorem of Goldberg and West \cite{GW}, with the topological proof of Alon and West~\cite{AW}. The colors will record the axes of the successive steps.

For exact enumeration, length doubling in the simple cubic lattice is studied by Schram, Barkema and Bisseling \cite{Schram}. Jensen \cite{Jtm} develops a transfer matrix method in the square lattice. Zbarsky \cite{Zbarsky} exploits sparsity at selected parallel lines and hyperplanes to obtain subexponential enumeration in length. We use sparsity at a cut, with a different way of selecting the cut and a determinant to remove the need to keep track of pairings across it. The use of determinants for connectivity in graph enumeration has an important precedent in the work of Bodlaender, Cygan, Kratsch and Nederlof \cite{BCKN}. Our complexity parameter is the size of the selected edge set even when the surrounding box has order $n^d$ sites.

A shorter informal account of the series, sparse cuts and a finite concave approximation to the entropy preceded this paper. All proofs for those results are given here. The estimates for individual types rely on additional arguments. Throughout, an exact series means specified finite terms with a proved summable error. We make no claim that the growth rate was previously inaccessible to arbitrary precision.

\subsection{Organization}

Sections~\ref{sec:walks}--\ref{sec:close} prove Theorem~\ref{main}. The determinant formula is a way to specify its terms with local constraints. The first part of the proof only needs to know what those determinants count. Sections~\ref{sec:cuts} and \ref{sec:cost} prove Theorem~\ref{enum}. Sections~\ref{sec:ent}--\ref{sec:fixedpoly} develop the estimates for fixed types. Section~\ref{sec:pressure} uses them to compare weighted ensembles. Section~\ref{sec:adaptive} proves the little-oh assertion of Theorem~\ref{entropy} and the adaptive precision estimate.

\section{Weights, determinants and polygon doubling}\label{sec:walks}
\sectionmark{Polygon doubling}

\subsection{Axis polynomials}

Let $\tvec=(t_1,\ldots,t_d)\in[0,\infty)^d$. Each edge $e$ parallel to axis $i$ has weight $t_i$, written $t(e)$. Signs of steps are irrelevant. Products of weights are written $\tvec^{\rv}$, with $0^0=1$. Use the homogeneous polynomials
\[
 C_n(\tvec)=\sum_{|\rv|=n}C_{\rv}\tvec^{\rv},
 \qquad P_n(\tvec)=\sum_{|\rv|=n}P_{\rv}\tvec^{\rv}.
\]
Subscripts in bold refer to coefficients, numerical subscripts to the entire polynomial. At unit weights write $\mu_d$ for the walk growth rate, and denote the general rate by $\mu(\tvec)$. All logarithms are natural.

Cutting after a prescribed number of steps and translating the remaining portion to zero gives
\[
                   C_{n+k}(\tvec)\le C_n(\tvec)C_k(\tvec).
\]
Indeed the two pieces determine the whole walk, and allowing intersections between them can only increase the sum. If $x=\max_i t_i>0$, straight walks and unrestricted walks bound $C_n$ between $x^n$ and $(2dx)^n$. Division into blocks of length $m$ and a remainder shorter than $m$ now gives
\begin{equation}\label{submult}
 x\le \mu(\tvec)=\lim_{n\to\infty} C_n(\tvec)^{1/n}
        =\inf_{m\ge1} C_m(\tvec)^{1/m}\le 2dx .
\end{equation}
The conclusion also holds for $x=0$.

\subsection{Local formulas for polygons and paths}

Use $Q_m=[-m,m]^d\cap\Z^d$ and the same degree conditions and matrix as in \eqref{local}. For $F$ write $t(F)=\prod_{e\in F} t(e)$.

\begin{lem}\label{det}
The polygon polynomial satisfies
\begin{equation}\label{pdet}
                 P_m(\tvec)=m^{-2}\sum_F t(F)\det L_F .
\end{equation}
For walks from $o$ to $v\ne o$ of length $m$ in any finite box containing both endpoints, use degree one at $o,v$, degree zero or two elsewhere, omit the row and column at $o$, and keep the same entry rule. The walk polynomial is the analogous sum without the factor $m^{-2}$.
\end{lem}
\begin{proof}
Under \eqref{local} the nonisolated vertices are a union of disjoint cycles. For each cycle missing zero its block has zero row sums and kills the determinant. An isolated vertex contributes a diagonal one. For a single $m$-cycle through zero, ordering the remaining vertices along the cycle gives a tridiagonal block of size $m-1$ with diagonal two and neighboring entries $-1$. Its determinants by size satisfy
\[
                 D_0=1,\qquad D_1=2,\qquad
                 D_j=2D_{j-1}-D_{j-2},
\]
so $D_{m-1}=m$. This is the cycle case of the matrix-tree identity. Each translation class of polygons has exactly $m$ translates through zero. A nonempty finite set admits no nonzero translation symmetry, and all these translates fit into $Q_m$. These two factors of $m$ give \eqref{pdet}.

With endpoints $o,v$ the two odd-degree vertices must be in the same component. This component is a path and any additional cycle kills the determinant. Remove $o$ and order the block toward $v$. The diagonal now ends with a one, giving $D_{m-1}-D_{m-2}=1$ for $m\ge2$, and the determinant is one also for $m=1$. Each path has a unique traversal starting at $o$.
\end{proof}

An alternative comparison removes the final edge of a polygon through zero after choosing one of its two orientations deterministically. The last vertex of the resulting path determines the missing edge. Hence
\begin{equation}\label{open}
                 mP_m(\tvec)\le x C_{m-1}(\tvec).
\end{equation}
The choice of orientation costs no factor here. Choosing both orientations would give an extra two on the left.

\subsection{A join at an extreme face}

We use the elementary polygon join by replacing two opposite edges of a unit square with its other two edges, as in \cite[Section 3.2]{Hammond}. To control the change of weight, we first sort the available extreme edges by direction.

Relabel axes so $x=t_1\ge t_2\ge\cdots\ge t_d$. In any polygon the plane of maximal first coordinate contains an edge of the polygon. A vertex in that plane has only one possible neighbor strictly to its left and has no neighbor of the polygon strictly to its right. This includes polygons of zero span in coordinate one. Select the lexicographically first edge in this plane, sorting its two endpoints before comparing. This rule is translation invariant. Its direction belongs to $\{2,\ldots,d\}$.

\begin{prop}\label{join}
For all $m\ge4$,
\[
                       P_{2m}(\tvec)\ge
                       \frac{P_m(\tvec)^2}{d-1}.
\]
Consequently
\begin{equation}\label{bmono}
 B_m(\tvec):=\max\{x,(P_m(\tvec)/(d-1))^{1/m}\}
       \ \le B_{2m}(\tvec)\le\mu(\tvec).
\end{equation}
\end{prop}
\begin{proof}
Take an ordered pair with both marks in direction $i$. Reflect the second polygon in coordinate one. Translate it so its mark coincides with the first mark shifted by $+e_1$. The two polygons are in disjoint half-spaces. Delete their marks and insert two unit edges in direction one joining corresponding endpoints. The two remaining paths give a single polygon of length $2m$. Two factors $t_i$ have been replaced by $x$, which can only increase the weight.

To undo the join, look for a gap between consecutive first-coordinate levels having exactly $m$ vertices to its left. Connectivity implies that every intermediate level is occupied. The number of vertices on the left therefore strictly increases from gap to gap. The desired gap exists by construction and is unique. Its two crossing edges locate both marks, and reflection recovers the original ordered pair up to translation of each member. This argument also recovers the direction of the marks.

Let $Y_i$ be the weight of the class marked in direction $i$. Injectivity and the inequality between the quadratic and arithmetic means give
\[
 P_{2m}(\tvec)\ge \sum_{i=2}^d Y_i^2
         \ge\frac1{d-1}\left(\sum_{i=2}^d Y_i\right)^2 .
\]
This proves monotonicity under doubling. Iterate it and apply \eqref{open} and \eqref{submult} at the doubled lengths to get the upper bound in \eqref{bmono}.
\end{proof}

The edge replacement may change the type, so the first inequality of Proposition~\ref{join} is an inequality of values. The comparison at one prescribed type later in the paper uses a different join. In dimension three there are three translation classes of unit squares and no other four-cycles, so $B_4(\one)=(3/2)^{1/4}>1$. In particular the maximum in \eqref{bmono} on the sequence $s_j$ is always given by its polygon term at unit weights.

\section{Corner walks and their multiplicity}\label{sec:corner}
\sectionmark{Corner walks}

A \emph{corner walk} starts at zero, ends at $v$ with $v_i\ge0$, and stays in the closed box $\prod_i[0,v_i]$. Write $U_{\rv}$ and $U_n(\tvec)$ for its counts by type and its weight polynomial. Use $U_{\zz}=1$. Taking positive steps alone gives $U_{\rv}\ge1$ for every type.

Concatenate two corner walks by translating the second start to the first end. The two boxes have just that point in common, including when some of the side lengths vanish. The two lengths being known, the joining operation is injective. In particular
\begin{equation}\label{super}
 U_{\rv+\sv}\ge U_{\rv}U_{\sv},
 \qquad U_{n+k}(\tvec)\ge U_n(\tvec)U_k(\tvec).
\end{equation}
In the second inequality the lengths suffice to recover the weight contribution of each input pair even though its individual types are unspecified.

\subsection{The record of a reflection}

The unfolding argument below is a coordinate version of the decreasing-span mechanism of Hammersley and Welsh \cite{HW}. For the use of unfolding to obtain paths between corners of rectangles see Duminil-Copin, Kozma and Yadin \cite[Lemma 5]{DKY}. Each reflection keeps the type. We give the inverse description because we will use it after cutting walks into many pieces, and again with the multiplicity measured by the displacement of the image.

\begin{lem}\label{fold}
There is a type-preserving map from walks of length $n$ to corner walks of that length, with at most
\[
                  \exp(4d\sqrt n)
\]
preimages of each output. If the output ends at $v$, the upper bound can be replaced by
\[
                  \exp\left(4\sum_{i=1}^d\sqrt{v_i}\right).
\]
\end{lem}
\begin{proof}
Fix one of the coordinates and suppress translations until the end of a stage. At a stage for the starting point, if the start is a global minimum, stop. Otherwise find the first index $i$ of a global minimum $b$ and reflect the whole prefix through the plane of that level. The strict prefix was strictly above $b$ and is now strictly below it. It cannot hit the rest of the walk, whose levels are all at least $b$. Reflection fixes the pivot and changes the sign of a subset of the steps along this axis.

Repeat until the starting point is a minimum. The successive pivot indices $i_1,\ldots,i_k$ strictly decrease, since every new minimum must occur in the strict prefix of the old pivot. Put $i_{k+1}=0$. At the instant before reflection $j$ let $b_j$ be the current minimum and $h_j$ the range on the prefix $[0,i_j]$. The strict prefix moves into $[b_j-h_j,b_j-1]$ and attains its lower endpoint. Thus the next pivot is at $b_j-h_j$, or the start is at that level if the process has finished. In particular
\[
                       h_1>h_2>\cdots>h_k>0.
\]
This argument allows ties for the minimum in the unreflected suffix.

Once reflected, the pivot itself stays fixed. After its reflection every vertex earlier in time is strictly below the pivot and subsequent reflections can only lower that vertex. In the output of the stage, therefore, the pivots in reverse order are the first hits of the levels
\begin{equation}\label{hits}
              h_k,\quad h_k+h_{k-1},\quad\ldots,\quad
              h_k+\cdots+h_1
\end{equation}
relative to the resulting start. A list of the $h_j$ suffices to find the pivot indices, undo the reflections and recover the original walk up to translation. The sum of the list is bounded by the range of the output in this coordinate.

For the endpoint stage reverse time and negate the chosen coordinate, perform the starting-point stage, and undo the reversal and negation. In the original coordinates this raises suffix levels, leaving the start fixed. The starting minimum persists and the endpoint is now a maximum. The range after the first stage cannot have decreased. Both lists for this coordinate have sums bounded by the final displacement in it. Processing the other coordinates leaves all these levels unchanged. At each stage one can translate the initial vertex back to zero to eliminate the freedom of translation.

If $l\ge1$, the number of strictly decreasing positive lists of sum at most $l$ is at most $e^{2\sqrt l}$. Weighting a part $a$ by $e^{-a/\sqrt l}$, every such list has weight at least $e^{-\sqrt l}$, and all lists together have weight
\[
 \prod_{a\ge1}(1+e^{-a/\sqrt l})
 \le \exp\left(\sum_{a\ge1} e^{-a/\sqrt l}\right)
 \le e^{\sqrt l}.
\]
For $l=0$ only the empty list occurs. Apply this to both lists per coordinate. The output and the lists allow all stages to be inverted in reverse order. Finally $v_i\le n$ for every $i$.
\end{proof}

\subsection{Consequences for the two ensembles}

For every type of size $n$ we have
\begin{equation}\label{coefffold}
             U_{\rv}\le C_{\rv}\le e^{4d\sqrt n}U_{\rv}.
\end{equation}
In particular, multiplication by $\tvec^{\rv}$ and summation, followed by \eqref{submult} and \eqref{super}, gives
\begin{equation}\label{two}
 U_n(\tvec)^{1/n}\le \mu(\tvec)
 \le C_n(\tvec)^{1/n}\le U_n(\tvec)^{1/n}e^{4d/\sqrt n}.
\end{equation}
For the first inequality, concatenate any number of copies of length $n$ and bound the resulting total weight by that of all walks at the larger length.

The outer terms in \eqref{two} already give an elementary comparison for every weight vector. It uses open paths in endpoint-dependent boxes. Formula~\eqref{product} will instead use only cycles, with a single determinant sum at each scale. A second difference is that the join in Proposition~\ref{join} reads the splitting location from the polygon without a marked origin.

One can sharpen the universal exponent in \eqref{coefffold} by observing that $\sum_i v_i\le n$ and applying Cauchy--Schwarz. We keep the factor $4d$ in order to use the same constants throughout. The bound in terms of $v$ will matter when the output has small displacement.

\section{Closing four walks}\label{sec:close}
\sectionmark{Closing four walks}

\subsection{Copies with a common endpoint}

The geometric idea of closing four walks by four added edges occurs in \cite[Figure 2 and proof of Proposition 3]{DKY}. Here the four boxes can be rectangular. We retain the axis of each step when reflecting a copy, so the inserted edges account for the full change in the aggregate type.

We use all $d$ coordinates, writing the endpoint of a corner walk as $(a,b,w)$ with $w\in\Z_{\ge0}^{d-2}$. For $d=2$ the last coordinate group is empty. Choose four walks independently from any class of corner walks of the same length $n$ having that endpoint. In each copy reflect the coordinate groups according to the table and start at the current position. After each copy insert the indicated step. Start the whole construction at zero.

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Copy & Signs & End before insertion & Inserted step\\
\midrule
1 & $(+,+,+)$ & $(a,b,w)$       & $+e_2$\\
2 & $(-,+,-)$ & $(0,2b+1,0)$   & $-e_1$\\
3 & $(-,-,+)$ & $(-a-1,b+1,w)$ & $-e_2$\\
4 & $(+,-,-)$ & $(-1,0,0)$     & $+e_1$\\
\bottomrule
\end{tabular}
\end{center}

For the first coordinate the copies lie in either $[0,a]$ or $[-a-1,-1]$. For the second the intervals are $[0,b]$ and $[b+1,2b+1]$. The four projected boxes use the four different choices of intervals. They are disjoint even if one or both of $a,b$ vanish. The closing step returns to zero. These are unit edges in a lattice graph, so no new vertex can occur inside an inserted step. This yields a simple polygon of length $m=4(n+1)$ and works also at $n=0$.

In the rooted unoriented output the edge from $-e_1$ to zero fixes the traversal by declaring it last. The first copy has no negative first coordinate, and for $n=0$ the first step is $+e_2$. The block lengths then recover the four inputs. Thus if the class has total weight $H$, we have
\begin{equation}\label{four}
                    mP_m(\tvec)\ge t_1^2t_2^2 H^4 .
\end{equation}
If all input types are $\qv$ the output type is exactly
\begin{equation}\label{outtype}
                         4\qv+2e_1+2e_2 .
\end{equation}
It is the common endpoint that makes the rectangular placement work. We have not required the four walks to have the same shape.

\subsection{Control of small transverse weights}

For the moment take $d=3$, $x=t_1\ge y=t_2\ge z=t_3$. We prove
\begin{equation}\label{sand}
        B_m(\tvec)\le B_{2m}(\tvec)\le\mu(\tvec)
                 \le B_m(\tvec)\exp(64/\sqrt m)
\end{equation}
for every positive multiple $m$ of four. Only the last inequality remains. All quantities are homogeneous of degree one. We can suppose $x=1$, the case of all zero weights being immediate.

For $m=4(n+1)$ and $n\ge1$ there are at most $(n+1)^3$ endpoints. By Lemma~\ref{fold} some endpoint has mass
\[
              H\ge\frac{C_n(\tvec)e^{-12\sqrt n}}{(n+1)^3}
                \ge\frac{\mu(\tvec)^n e^{-12\sqrt n}}{(n+1)^3}.
\]
Suppose $y\ge m^{-1/2}$. Equations~\eqref{four} and \eqref{bmono}, with $\mu(\tvec)\le6$, give
\begin{align*}
 m\log\frac{\mu(\tvec)}{B_m(\tvec)}
 &\le4\log6+48\sqrt n+12\log(n+1)+\log(2m)-2\log y\\
 &\le4\log6+24\sqrt m+12\log m+\log(2m)+\log m\\
 &\le64\sqrt m .
\end{align*}
The last line uses $\log m\le\sqrt m$ for $m\ge1$.

As $y$ approaches zero, the cost of the required steps in direction two would spoil this estimate. A walk of length $k$ with $l$ transverse steps has at most $l+1$ runs of steps along the first axis. Each run has just one sign, since an immediate reversal would repeat a vertex. Choosing positions of the transverse steps, their four possible directions and the signs of the intervening runs gives
\[
          C_k(\tvec)\le2\sum_{l=0}^k\binom kl(8y)^l
                   =2(1+8y)^k .
\]
Since $B_m\ge1$, for $y<m^{-1/2}$ this gives a logarithmic error at most $8/\sqrt m$. Finally $m=4$ follows from $\mu\le6$. This proves \eqref{sand} including the case of support on a single axis.

In fixed dimension $d$ the same argument gives an $O_d(m^{-1/2})$ logarithmic bound whenever $x>0$, with $(n+1)^d$ possible endpoints, reflection loss $e^{4d\sqrt n}$ and transverse factor $4(d-1)y$ after normalization. The extra term $x$ in $B_m$ is essential for uniformity since all polygon terms vanish on a single axis.

\subsection{The product and dyadic terms}

\begin{proof}[Proof of Theorem~\ref{main}]
At unit weights in dimension three, $p_m=P_m(\one)$ by Lemma~\ref{det}. On $s_j$ the polygon term wins in \eqref{bmono}. Thus
\[
                \frac{B_{2m}(\one)}{B_m(\one)}
               =\left(\frac{2p_{2m}}{p_m^2}\right)^{1/(2m)}
                      \qquad(m=s_j).
\]
Multiplication from $j=0$ to $J-1$ gives $B_{s_J}(\one)$ after including $B_4(\one)$. Equation~\eqref{sand} gives convergence and bounds the remaining logarithmic error.

For any $\tvec$ with maximum weight one put $a_j(\tvec)=\lfloor 2^j B_{m_j}(\tvec)\rfloor$. Since $1\le B_4(\tvec)\le(3/2)^{1/4}$, we have $a_0(\tvec)=1$. Two successive doublings and monotonicity give $a_j(\tvec)\ge2a_{j-1}(\tvec)$. For unit weights \eqref{adef} is exactly this rounding rule. The sum in \eqref{series} through $J$ telescopes to $2^{-J}a_J$. More generally,
\begin{align*}
 0\le\mu(\tvec)-2^{-J}a_J(\tvec)
 &\le 2^{-J}+6(1-\exp(-64/\sqrt{m_J}))\\
 &\le 2^{-J}+384/\sqrt{m_J}
 =193\cdot2^{-J}.
\end{align*}
This proves both formulas and the uniform extension of the series.
\end{proof}

\section{A signed sum with a cut selected by counts}\label{sec:cuts}
\sectionmark{Choosing the cut}

We next address the cost of the finite expressions. The side length of the box in \eqref{pdef} is of order $m$, so a full cross section may have order $m^{d-1}$ edges. Only a small proportion of these edges can be present in a typical cut through a configuration of $m$ edges. The difficulty is that the best position for the cut can depend on the configuration being counted.

Zbarsky \cite{Zbarsky} obtains the time bounds $\exp(O(\sqrt{m\log m}))$ for dimension two and $\exp(O_d(m^{1-1/d}\log m))$ for higher dimensions. His analysis identifies the costs of locating crossings and of matching boundary entries. Even if the number of crossings is small, an arbitrary set of pairings of $k$ entries can cost order $k\log k$ bits to describe. The determinant approach of \cite{BCKN} suggests expanding connectivity as a signed sum so that a pairing of distant boundary entries is unnecessary. Here the determinant itself has a nonzero off-diagonal entry only where an edge was selected. This feature lets the same cut control the edge and determinant expansions.

\subsection{A general local rule}

We work on a finite box $Q$ in $\Z^d$ with at most $O(m)$ lattice points along each side. Fix a root $o\in Q$. At any vertex we may prescribe a set of allowed degrees among $0,\ldots,2d$. Allow individual edges to be prescribed present or absent. Take a total of $m\ge1$ selected edges, with counts by axis prescribed, and use $L_F$ with $o$ omitted. We will evaluate
\begin{equation}\label{general}
                 \sum_F \det L_F
\end{equation}
subject to these restrictions. Optionally prescribe also the number of vertices of each degree. All such counts are at most $|Q|$. Isolates keep a diagonal one.

Expand the determinant by bijections between ordered row and column lists, initially both $Q\setminus\{o\}$ in the same order. Call a nonzero off-diagonal assignment $u\mapsto v$ an arrow. It is allowed if the edge $\{u,v\}$ is selected, and contributes $-1$. A diagonal assignment contributes $\max(1,\deg_F(u))$. The term also carries the sign of the bijection. Both orientations of an edge may be used in the same bijection. An edge may occur with no arrow.

\begin{lem}\label{cut}
For each nontrivial box of longest side $L$ measured in lattice points there is a rule selecting a cut perpendicular to a longest side, with the following properties for any choice of at most $m$ internal edges.
\begin{enumerate}
\item Each child has length at most $2L/3$ in the cut direction.
\item At most $6m/L$ selected edges cross the cut.
\item The choice is certified by $O(\log(2L))$ exact counts of selected edges in prescribed sets. These sets can be specified successively using the preceding counts. Each edge set admits exactly one record.
\end{enumerate}
\end{lem}
\begin{proof}
Choose the first longest side. Index the gaps along it by the number of layers to their left. Take the middle interval of gaps
\[
        \mathcal I=\{\lceil L/3\rceil,\ldots,\lfloor 2L/3\rfloor\}.
\]
It has at least $L/6$ elements by rounding for $L\ge6$ and directly for $2\le L\le5$. Each edge crosses at most one of the gaps. The average count of selected edges crossing a gap in $\mathcal I$ is therefore at most $6m/L$.

Record the total in $\mathcal I$. If more than one gap remains, bisect the interval into halves whose sizes differ by at most one, with the shorter half first when necessary. Record both totals, keep the half with smaller average and break ties to the left. Repeat. On each step the average does not increase. At termination it is the count of the selected gap. Every step is determined by the selected edges and all the counts concern specified subsets of internal edges. This gives the record and the three assertions.
\end{proof}

Two details of the rule will be used. For an odd number of gaps it is the average that must be compared. Also the total on a discarded half remains part of the record, even though that half is never bisected again in this selection. Keeping these totals as exact constraints is what ensures that a summand belongs to a single branch of the ensuing recursion.

\subsection{Data at a recursive call}

At a box $Q'$ let a call carry the following data.
\begin{enumerate}
\item There are ordered lists $R,D$ of remaining rows and columns. They can be different subsets of $Q'$, since an arrow crossing an earlier cut uses a row on one side and a column on the other.
\item At each vertex there is a count of selected incidences from edges going outside the current box. These exterior edges have already been decided. They affect degrees even if they carry no arrows.
\item There is a list of pairs $(A,k)$ requiring exactly $k$ of the internal edges in $A$ to be selected. It includes the axis counts, which must be nonnegative and sum to at most $m$. Additional sets arise by restricting the sets in the cut records.
\item When degree totals are prescribed, each call carries their values for the vertices of its box.
\end{enumerate}
The fixed edge constraints and vertex degree rules are inherited by restriction. Initially there are no exterior incidences. At any subsequent call the degree is the sum of the given exterior count and the selected internal incidences.

The value of the call is the sum over admissible internal sets and bijections $R\to D$ using only internal arrows and diagonal assignments. Signs use the specified list orders. If the two lists have unequal size the value is zero. Empty lists give the empty bijection of sign $+1$. A one-vertex box has no internal edges. All edge counts must then vanish, the final degree can be checked, and the diagonal factor is used only if both lists contain the vertex.

\subsection{One step and its sign}

For a box with at least two vertices, branch on all records of Lemma~\ref{cut}. This means trying integer totals in $[0,m]$, requiring the two children of each bisected interval to add to its parent total, and executing the prescribed choice of half. Impose every recorded total as an edge count, and reject records violating the bound on the final count.

Fix the resulting gap. Choose exactly the recorded number of selected edges on it, forming a set $S$. Check the fixed edge constraints on the gap. For each member of $S$ choose which of its two arrows are used. Reject any arrow with an unavailable row or column or any reuse of a row or column. Remove the used rows and columns. A residual assignment between the children would be an additional crossing arrow, so all remaining assignments must be internal.

For each count $(A,k)$, including the newly recorded ones, subtract $|S\cap A|$ from $k$. Split the remainder in every possible nonnegative way between the two restrictions of $A$ to internal edges of the children. Reject negative remainders and inconsistent axis totals. An edge can contribute to several counts. Degree totals, if specified, split between the two disjoint vertex sets without a subtraction. For each endpoint of $S$ increase its exterior incidence count by the number of edges of $S$ at it.

\begin{lem}\label{sign}
For each such choice the contribution is a fixed sign times the product of the two child sums. The fixed sign depends only on the lists, the cut and the crossing arrows.
\end{lem}
\begin{proof}
Let $k'$ be the number of crossing arrows. Move their rows to the front of $R$ in their original order and their assigned columns to the front of $D$ in matching order. Next group each remaining list by left child and then right child, preserving the relative order in each group. Use the resulting group orders in the child calls. If any two corresponding groups have unequal size, there is no term.

Write $\sigma_R,\sigma_D$ for the two reorderings. In reordered coordinates the bijection matrix is block diagonal with an identity block of size $k'$ and then the two child bijections. Returning to the original orders and inserting the entry factors of the crossing arrows produces the multiplier
\[
                 \operatorname{sgn}(\sigma_R)
                 \operatorname{sgn}(\sigma_D)(-1)^{k'}.
\]
All diagonal and internal arrow factors occur inside the child sums. The choice of a child term cannot affect the fixed multiplier.
\end{proof}

\begin{prop}\label{rec}
Summing the signed products over the choices above returns \eqref{general}.
\end{prop}
\begin{proof}
An individual term at any call determines its record by Lemma~\ref{cut}. It then specifies $S$ and its arrows, and the exact splits by counting its internal edges and vertices in the two children. Its residual bijection gives two child terms. Conversely, take a pair of child terms consistent with one branch. Their union with $S$ obeys the parent degree and edge rules. Every aggregate count in the record has its specified value, so applying the cut rule to the union returns exactly this branch's gap and record. The two child bijections together with the crossing arrows give a bijection on the parent lists. The two operations are inverse, and Lemma~\ref{sign} accounts for the term weight. Induction from the singleton boxes proves the assertion.
\end{proof}

For example, a row on the left and a column on the right used in a crossing arrow disappear from different lists. A construction that retained just the set of vertices of a boundary path could lose this distinction. Here every sign interaction with an arrow already placed is accounted for at the first cut at which its endpoints separate.

\section{The cost of dissection}\label{sec:cost}
\sectionmark{Cost of dissection}

\subsection{Aggregate counts and cut complexity}

Follow any sequence of calls from a root to a singleton. After at most $d$ splits the maximum $L$ is at most two thirds of its value at the start of that group of splits. In fact any side that has been split is already below the required threshold, and the longest side is chosen next. Thus the depth is $O_d(\log(2m))$ and each dyadic range of $L$ is visited only $O_d(1)$ times.

At most $O_d(\log^2(2m))$ counts are present in a call. This follows by adding $O(\log(2L))$ counts at each ancestor. A restriction does not increase the number in either child. Each count has at most polynomially many values in $m$, including the optional degree counts. Hence the branching factor from choosing a record and splitting all the counts is at most
\[
                    \exp\big(O_d(\log^3(2m))\big)
\]
at a node. The logarithm of the product of these factors along the branch is $O_d(\log^4(2m))$.

The main cost comes from the locations of $S$ and the arrow choices there. With $A=L^{d-1}$ as the maximum number of available crossing edges, the branching factor for these choices is at most
\begin{equation}\label{N}
          N(L)=\sum_{0\le i\le\min(A,\lfloor6m/L\rfloor)}
                       \binom Ai4^i .
\end{equation}
The four choices are the subsets of the two possible arrows. There is no ordering factor for the elements of $S$.

\begin{lem}\label{logcost}
Along any branch,
\[
                   \sum_{\text{calls}}\log N(L)
                       =O_d(m^{1-1/d}),
\]
with the sum taken over nonsingleton calls.
\end{lem}
\begin{proof}
Put $l=m^{1/d}$. For $L\le l$ use $N(L)\le5^{L^{d-1}}$. Since $d\ge2$, the geometric decrease of the largest side bounds the sum in this range by $O_d(l^{d-1})$.

For $L>l$ we claim
\begin{equation}\label{largecut}
          \log N(L)\le C_d\frac mL\left(1+\log\frac{L^d}{m}\right).
\end{equation}
If $6m/L\ge A$ the bound by $5^A$ suffices. Otherwise let $w=6m/L<A$. For $1\le i\le w$,
\[
               \binom Ai4^i\le(4\mathrm e A/i)^i
                             \le(4\mathrm e A/w)^w .
\]
The last inequality uses monotonicity for $0<i\le A$. There are at most $1+w$ terms including the empty subset. Taking logarithms and using $\log(1+w)\le w$ proves \eqref{largecut}, also when $w<1$.

On $2^jl<L\le2^{j+1}l$ the bound is
\[
                      O_d\big(l^{d-1}(j+1)2^{-j}\big).
\]
The number of visits to each range is bounded in terms of $d$. Summing over $j\ge0$ finishes the proof.
\end{proof}

The distinction between $L^d/m$ in \eqref{largecut} and a bound by an arbitrary polynomial in $m$ matters most where $L$ is comparable to $m^{1/d}$. At that scale the cut can be dense. Bounding all locations independently by coordinates with $\log m$ bits would give a spurious factor in the exponent.

\subsection{Bit bounds and space}

\begin{proof}[Proof of the enumeration bound for \eqref{general}]
Process one choice at a time, evaluating the two children in order. The time for a node is bounded by its number of choices times a polynomial in $m$ plus the sum of times for its child calls. Subset indices in increasing order and the at most four arrow choices per selected edge can be listed with polynomial delay. Records, splits, restrictions and signs also require polynomial work per choice, including failed attempts, since the bounds above count choices before feasibility tests. Empty choices can be handled with one unit of overhead.

For a direct tree bound, count a pair of recursive calls as two outgoing branches. At each node bound the sum of its children's costs by twice the number of choices times the larger child cost among all choices there. Including a polynomial per-node overhead, the total is bounded by a polynomial times the largest product of branching bounds on a branch times the depth, with a factor of two per level. Lemma~\ref{logcost} and the count analysis bound the logarithm by
\[
                  O_d\big(m^{1-1/d}+\log^4(2m)\big)
                   =O_d(m^{1-1/d}).
\]

To justify the polynomial arithmetic costs, a box of $q$ sites has at most $dq$ internal edges. Every subproblem has at most $2^{dq}$ edge sets and at most $q!$ possible bijections per set. Each full product has absolute value at most $(2d)^q$. The same bound $2^{dq}q!(2d)^q$ on the sum of absolute values controls intermediate partial sums by the unique decomposition of Proposition~\ref{rec}. Child products have polynomial bit length as well. Since $q=O_d(m^d)$, elementary integer arithmetic suffices.

At any instant one may keep just the sequence of ancestors, their current choice indices, the partial sums and the first child result while working on the second. All the vertex lists, incidences and edge subsets at each level have polynomial descriptions even when represented explicitly. The depth bound therefore gives polynomial space.
\end{proof}

\subsection{Walk, polygon and tree coefficients}

\begin{proof}[Proof of Theorem~\ref{enum}]
Lemma~\ref{det} gives polygons directly after the final exact division by $m^2$. For unrestricted walks starting at zero sum over possible endpoints $v\ne0$ in $Q_m$. For corner walks instead sum over $v\in[0,m]^d\cap\Z^d$ with $v\ne0$, using the box $\prod_i[0,v_i]$ for each term. The proof of Lemma~\ref{cut} allows sides of length one in lattice points. Each sum and the full set of axis types require only polynomially many applications of \eqref{general}.

For trees, take edge subsets with $m$ edges, exactly $m+1$ nonisolated vertices and root of positive degree. This can be enforced by the optional degree counts, summing over compatible counts if needed. Any component on nonisolated vertices missing the root gives zero row sums in its block. A connected term on $m+1$ nonisolated vertices is a tree, since it has $m$ edges. Its reduced Laplacian has determinant one. To see this remove a leaf other than the root. Its diagonal is one, and elimination subtracts one from its neighbor's diagonal if the neighbor is present. This gives precisely the smaller reduced tree matrix. The final empty determinant is one. Isolates never affect the product. All trees containing the root lie in the box of radius $m$ about the root.
\end{proof}

Here a lattice tree is an edge set whose nonisolated part is a tree. Two adjacent vertices of the tree need not use their joining lattice edge. This distinguishes the convention from trees specified by an induced vertex set. Jensen \cite{Jtree} studies exact enumeration of lattice animals and trees in the square lattice. For translation classes in our tree convention one may divide by $m+1$ by the same argument used for polygons.

\begin{cor}\label{precision}
For integer $J\ge1$ the partial sum through $J$ in \eqref{series} has a deterministic evaluation with $\exp(O(2^{4J/3}))$ bit operations and $2^{O(J)}$ space. In particular the bounds stated after Theorem~\ref{enum} hold for any prescribed dyadic accuracy.
\end{cor}
\begin{proof}
Only $p_{m_J}$ is needed. Theorem~\ref{enum} with $d=3$ applies at $m_J=4^{J+1}$. In \eqref{adef} one may bisect the integers from zero to $6\cdot2^J$ by \eqref{sand}. The powers and comparisons have polynomial cost in $m_J$. Finally take the least $J$ with $193\cdot2^{-J}\le\eps$.
\end{proof}

An analogous evaluation at positive rational axis weights first obtains the integer coefficients. Clearing denominators in the homogeneous polynomial and comparing powers then involves only integers of bit length polynomial in $m$ and the input bit length at fixed $d$. Zero weights can simply be set to zero before these comparisons.

\section{Entropy at fixed frequencies}\label{sec:ent}
\sectionmark{Entropy at fixed frequencies}

The comparison in \eqref{two} is for a sum over all types. In this section we first define the entropy on rational frequencies and extend it by a finite envelope. We then compare two nearby frequencies directly.

\subsection{Limits on rays and an envelope}

For $\av\in\Delta_d\cap\mathbb Q^d$, let $b$ be the smallest positive integer such that $b\av$ is integral. By \eqref{super}, $\log U_{kb\av}$ is superadditive in $k$ and lies between $0$ and $kb\log(2d)$. Thus
\begin{equation}\label{ray}
 h(\av)=\lim_{k\to\infty}\frac{\log U_{kb\av}}{kb}
        =\sup_{k\ge1}\frac{\log U_{kb\av}}{kb}
        =\lim_{k\to\infty}\frac{\log C_{kb\av}}{kb},
\end{equation}
where \eqref{coefffold} gives the last equality. In particular, $h$ vanishes at the simplex vertices by the count of straight corner walks.

Let $H_m$ be the upper concave envelope of the finite table of values $m^{-1}\log U_{\rv}$ at $\rv/m$, for $|\rv|=m$. Precisely, put
\begin{equation}\label{envelope}
 H_m(\av)=\max\left\{\frac1m\sum_{\rv}\theta_{\rv}\log U_{\rv}:
 \ \theta_{\rv}\ge0,\quad\sum_{\rv}\theta_{\rv}\rv=m\av\right\},
\end{equation}
with all sums taken over these types. The constraints imply $\sum_{\rv}\theta_{\rv}=1$. Feasibility follows from the simplex vertices. The graph of the envelope is the upper surface of the convex hull of the table, so it is continuous and piecewise affine, including at the boundary. Equivalently its hypograph is the convex hull of the table plus a downward ray. Its finitely many nonvertical upper facet inequalities represent $H_m$ as a finite minimum of affine functions on the simplex.

\begin{prop}\label{uniform}
The function in \eqref{ray} has a unique continuous extension to $\Delta_d$. It is concave, invariant under coordinate permutations, and satisfies
\begin{equation}\label{uniformerr}
 0\le h(\av)-H_m(\av)
            \le\frac{4d}{\sqrt m}+\frac{d\log(m+1)}m .
\end{equation}
\end{prop}
\begin{proof}
First take rational $\av$. There is a rational maximizing vector in \eqref{envelope}, since a vertex of the rational feasible polytope suffices. For an integer $k$ clearing the denominators, concatenate $k\theta_{\rv}$ corner walks of each specified type, in a fixed order. Their lengths are known, so \eqref{super} gives
\[
              \log U_{km\av}
                 \ge k\sum_{\rv}\theta_{\rv}\log U_{\rv} .
\]
Using \eqref{ray} proves the first inequality.

For the other direction take $N$ a multiple of $m$ and of $b$. Split a walk of type $N\av$ into $N/m$ successive pieces of length $m$. The list of piece types has at most $(m+1)^{dN/m}$ possibilities. For a given list, translate each piece to zero. The number of walks for the list is at most the product of the corresponding $C_{\rv}$. Using \eqref{coefffold} and then \eqref{envelope} with the empirical proportions gives the bound
\[
                       \exp\big(NH_m(\av)+4dN/\sqrt m\big)
\]
for that product. Include the number of lists, divide the logarithm by $N$ and pass to the limit. This proves \eqref{uniformerr} on a dense subset. The envelopes are therefore uniformly Cauchy there, and by continuity on all of $\Delta_d$. Their uniform limit extends $h$ with the asserted properties.
\end{proof}

The bound \eqref{uniformerr} controls an optimization over the entire table at length $m$. A table entry could in principle lie far below its own concave envelope. We will need an additional argument in Section~\ref{sec:bisect} to rule this out.

\subsection{Deleting positions and unfolding the fragments}

\begin{lem}\label{delete}
Suppose $|\rv|=N$ and $\zz\le\qv\le\rv$ coordinatewise, with $a=N-|\qv|$. Then
\begin{equation}\label{deletion}
       C_{\rv}\le \binom Na(2d)^a
                   \exp\big(4d\sqrt{(a+1)(N-a)}\big)U_{\qv} .
\end{equation}
\end{lem}
\begin{proof}
Delete the first $r_i-q_i$ occurrences of axis $i$ from the step sequence for each $i$. Record their positions in the original sequence and the deleted signed steps. The undeleted pieces are at most $a+1$ contiguous intervals of the original walk. Each is self-avoiding after translation to zero. Apply Lemma~\ref{fold} to each piece separately and concatenate the resulting corner walks. This gives one corner walk of type $\qv$.

The stored positions determine the piece lengths $n_j$, including any empty pieces. They determine exactly where to cut the resulting corner walk. By Lemma~\ref{fold}, for fixed records and output the number of possible lists of original pieces is at most
\[
            \prod_j\exp(4d\sqrt{n_j})
              \le\exp\big(4d\sqrt{(a+1)(N-a)}\big).
\]
Their step sequences and the deleted steps recover the input. This proves \eqref{deletion} even if $a=N$.
\end{proof}

This construction avoids assuming that simply removing a step and shifting the remaining suffix preserves self-avoidance. A loop could arise at the cut. Each fragment is first put in its own corner box, so joining the pieces costs only their reflection records.

\begin{proof}[Proof of \eqref{mod}]
Take $\av,\bv$ rational, and choose $N$ along their common admissible lengths. Put $\rv=N\av$, $\sv=N\bv$ and $q_i=\min(r_i,s_i)$. The deleted number $a$ is $Nu$. By \eqref{super}, $U_{\qv}\le U_{\sv}$ since there is a corner walk of the difference type. In \eqref{deletion} use $\binom Na\le e^{NH_2(u)}$, from the binomial theorem with probabilities $u,1-u$ and the endpoint convention. Now divide by $N$ after taking logarithms, take the limit and use \eqref{ray}. Interchanging the frequencies gives the absolute value bound. Continuity extends it to all pairs.
\end{proof}

For $u$ close to zero the right side of \eqref{mod} is $O_d(\sqrt u)$. Thus a grid of axis frequencies also approximates the entropy on the boundary. An exact entrywise estimate on this grid follows next.

\section{Bisection of the axis sequence}\label{sec:bisect}
\sectionmark{Bisection of types}

Given a walk of type $2\rv$, a cut at half of its length need not yield two walks of type $\rv$. To force that type on both sides we use several cuts, with the number of cuts bounded in terms of dimension alone.

\subsection{The necklace theorem}

We use the following bisection theorem of Goldberg and West \cite{GW}. We include the continuous argument of Alon and West \cite{AW} and the reduction to cuts between letters.

\begin{lem}\label{necklace}
Let a linearly ordered word have $2r_i$ occurrences of symbol $i$ for $1\le i\le d$. With at most $d$ cuts between consecutive symbols, its pieces can be divided into two groups, each having $r_i$ occurrences of every symbol.
\end{lem}
\begin{proof}
Represent the word of length $2n$ by consecutive unit intervals colored by their symbols. The empty word is immediate. For $z=(z_0,\ldots,z_d)$ on the unit sphere in $\R^{d+1}$ split $[0,2n]$ into consecutive intervals of lengths $2nz_j^2$. Give interval $j$ the sign of $z_j$, ignoring intervals of length zero. Take as the $i$th coordinate of a map into $\R^d$ the total signed length in color $i$. This map is continuous, since endpoints move continuously and a sign can change only through a zero length. It is odd. By the Borsuk--Ulam theorem it vanishes somewhere. Each color then has half its length in each of the two signs.

Merge adjacent intervals of equal signs. Among unit cells of a fixed color, call a cell split if both signs have positive length there. The total positive length in the split cells of that color is an integer, since the unsplit ones contribute integers. Give precisely that many split cells entirely to the positive sign and the rest to the negative sign. Do this for each color.

To bound the number of transitions after rounding, in every cell choose an interior point of its assigned sign from the original subdivision, away from its boundaries. This is possible by the definition of split cells. The signs read at these points, in their natural order, can have no more transitions than the original interval partition. Thus the rounded word needs at most $d$ cuts and its counts are exact.
\end{proof}

\subsection{A doubling estimate for one coefficient}

\begin{prop}\label{bisect}
Let $|\rv|=n\ge1$. With
\[
 D_d=2d+1+4d\sqrt{2(d+1)},\qquad
 E_d=\frac{D_d}{2(1-2^{-1/2})},
\]
one has
\begin{align}
 U_{\rv}^2&\le U_{2\rv}\le C_{2\rv}
                   \le \exp(D_d\sqrt n)\, U_{\rv}^2,\label{doubletype}\\
 0&\le n h(\rv/n)-\log U_{\rv}\le E_d\sqrt n .\label{exactentry}
\end{align}
\end{prop}
\begin{proof}
The first two inequalities in \eqref{doubletype} follow from concatenation and inclusion. For the last, take a walk of type $2\rv$ and apply Lemma~\ref{necklace} to its axis labels. Choose a fixed rule among all possible solutions, for instance the first list of transition positions in order of size and then lexicographic order. Use the first interval for group one and the subsequent intervals alternately for the two groups. Consecutive intervals assigned to the same group can always be merged in the lemma.

There are at most $(2n+1)^d$ possible lists by padding their positions with zeros. Translate each piece to zero and unfold it by Lemma~\ref{fold}. In each group concatenate the unfolded pieces in their original order. This gives an ordered pair of corner walks of type $\rv$. Given the cut list, their division back into pieces is specified. The number of possible preimages for a fixed list and output is at most
\[
                \exp\big(4d\sqrt{(d+1)2n}\big),
\]
by Cauchy--Schwarz applied to the piece lengths as in Lemma~\ref{delete}. In particular the list need not specify the types of the individual pieces. Using $\log(2n+1)\le 2\sqrt n$ proves \eqref{doubletype} with room in $D_d$.

Put $v_j=\log U_{2^j\rv}/(2^jn)$. These numbers converge to $h(\rv/n)$ by \eqref{ray}. The doubling bound gives
\[
             0\le v_{j+1}-v_j\le
                       \frac{D_d}{2\sqrt n}\,2^{-j/2}.
\]
Summing from $j=0$ and multiplying by $n$ proves \eqref{exactentry}.
\end{proof}

Equations~\eqref{coefffold} and \eqref{exactentry} imply \eqref{localwalk}. In particular the gap at a grid point between the envelope \eqref{envelope} and the entry of the same type is at most $E_d/\sqrt n$. For a fixed rational frequency one may also obtain $h$ by summing the nonnegative differences $v_{j+1}-v_j$. The individual terms involve logarithms and the error estimate is independent of how close the frequency is to a face.

\subsection{A finite comparison between walk types}

For types $\rv,\sv$ of size $n$, \eqref{deletion} and $U_{\min(\rv,\sv)}\le C_{\sv}$ give
\begin{equation}\label{typeratio}
 \left|\log\frac{C_{\rv}}{C_{\sv}}\right|
 \le \log\binom na+a\log(2d)+4d\sqrt{(a+1)(n-a)},
\end{equation}
where the minimum is coordinatewise and $a=\norm{\rv-\sv}/2$. The estimate does not require taking a limit in the type direction. We use the deletion method once more to compare different lengths whose difference depends only on $d$.

\section{Polygon counts of every admissible type}\label{sec:fixedpoly}
\sectionmark{Prescribed polygon types}

We now give a local comparison between paths and polygons. For a polygon to close, positive and negative steps balance separately on each axis. Moreover, a simple cycle cannot be contained in one coordinate line. This proves necessity of the admissibility condition in Theorem~\ref{entropy}.

\subsection{Adding two steps in a prescribed direction}

\begin{lem}\label{bump}
For any type $\rv$ and any $i$,
\[
                        P_{\rv+2e_i}\ge P_{\rv} .
\]
\end{lem}
\begin{proof}
As in the proof of Proposition~\ref{join}, select an edge $\{u,v\}$ in the face of maximal $i$th coordinate using a translation invariant rule. Replace it by the three edges of the path
\[
                         u,\ u+e_i,\ v+e_i,\ v .
\]
The two new vertices lie strictly beyond the original maximal face and are distinct. This adds two steps on axis $i$, with all other counts unchanged. The new maximal face contains exactly these two vertices and their joining edge. The incident edges down to the old face identify the original edge. The modification is therefore injective on translation classes.
\end{proof}

For example the rectangle types in two axes of lengths $2a,2b$ with $a,b\ge1$ are obtained by repeated application starting from a square. The same construction can add a previously unused axis, and gives sufficiency of the type condition in all dimensions.

\subsection{A comparison with no change of type}

\begin{prop}\label{polycomp}
There is a constant $F_d<\infty$ such that every admissible type of size $n$ satisfies
\begin{equation}\label{strong}
               e^{-F_d\sqrt n} C_{\rv}
                    \le P_{\rv}\le C_{\rv}.
\end{equation}
\end{prop}
\begin{proof}
Relabel so $r_1,r_2>0$. For the upper bound, select an edge $\{v-e_1,v\}$ entering the plane of maximal first coordinate. Such an edge exists since the first-coordinate span is positive. Break ties lexicographically. Remove this edge, traverse the resulting path from $v-e_1$ to $v$, and append the step to $v+e_1$. The new site lies strictly beyond the original maximal face. Translate the start to zero. This walk has type $\rv$, and removing the appended step and closing the path recovers the original polygon up to translation.

For the lower bound define
\[
             q_i=\left\lfloor
               \frac{r_i-2\one_{\{i=1,2\}}}{4}\right\rfloor,
             \qquad k=|\qv|,\qquad a=n-4k .
\]
All $q_i$ are nonnegative. The vector $\rv-(4\qv+2e_1+2e_2)$ has entries zero or two, so $4\le a\le4+2d$. If $k\ge1$, use Lemma~\ref{delete} to reach type $4\qv$ and then use Proposition~\ref{bisect} twice. This gives
\begin{align}
 C_{\rv}
 &\le\binom na(2d)^a
          e^{4d\sqrt{(a+1)(n-a)}}\,U_{4\qv}\notag\\
 &\le\binom na(2d)^a
     \exp\left(4d\sqrt{(a+1)(n-a)}
                  +D_d\big(\sqrt{2k}+2\sqrt k\big)\right)U_{\qv}^4 .
 \label{topieces}
\end{align}
The same conclusion for $k=0$ follows from the first inequality and $U_{\zz}=1$.

Among the $U_{\qv}$ corner walks of type $\qv$ some endpoint has at least $U_{\qv}/(k+1)^d$ representatives. Apply \eqref{four} at unit weights restricted to that class. Equation~\eqref{outtype} fixes the resulting type. Each output class has at most $4(k+1)$ translates through zero. Finally add a pair of steps in each of the needed directions using Lemma~\ref{bump}, with the directions taken in fixed order. We obtain
\begin{equation}\label{frompieces}
             P_{\rv}\ge
             \frac{U_{\qv}^4}{4(k+1)^{4d+1}} .
\end{equation}
The logarithms of the factors multiplying $U_{\qv}^4$ in \eqref{topieces} and of the denominator in \eqref{frompieces} are $O_d(\sqrt n)$ since $a$ is bounded by $4+2d$. This proves \eqref{strong}.
\end{proof}

The proof does not alter the proportions of a rare step by rounding away its entire axis. When $r_i=2$, those two steps can supply one of the connector directions or be added by Lemma~\ref{bump}. The comparison is uniform over these cases. Combined with \eqref{localwalk}, \eqref{strong} proves \eqref{localpoly}.

\begin{cor}\label{missing}
For $n$ even write $C_n^{\rm even}(\tvec)$ for the sum of the walk terms of size $n$ in which every axis count is even. For $n\ge4$ even and all nonnegative weights,
\[
 P_n(\tvec)\le C_n^{\rm even}(\tvec)-2\sum_{i=1}^d t_i^n
                 \le e^{F_d\sqrt n}P_n(\tvec).
\]
Both inequalities also hold coefficientwise.
\end{cor}
\begin{proof}
The subtracted monomials count precisely the walks supported on a single axis. All remaining types in this parity class are admissible. Apply Proposition~\ref{polycomp} and sum.
\end{proof}

In contrast to the four-copy argument of Section~\ref{sec:close}, this comparison holds at every even length. Its right side vanishes when just one axis is active. The subtraction accounts for the discrepancy with the walk polynomial at precisely those weights.

\section{Weighted growth and large deviations}\label{sec:pressure}
\sectionmark{Weights and frequencies}

The entrywise estimates imply equality of the two limiting growth rates for every fixed system of weights with at least two active axes. They give more information about which types contribute to these growth rates.

\subsection{Variational formulas}

Let $S=\{i:t_i>0\}$ be nonempty and let $\Delta_S$ denote the corresponding closed face of $\Delta_d$, on which $\alpha_i=0$ for $i\notin S$. Define on this face
\[
          f_{\tvec}(\av)=h(\av)+\sum_{i\in S}\alpha_i\log t_i.
\]
The pressure, or logarithmic growth rate, satisfies
\begin{equation}\label{var}
                    \log\mu(\tvec)=\max_{\av\in\Delta_S} f_{\tvec}(\av).
\end{equation}
Indeed by \eqref{localwalk}, for each supported type of size $n$ its total weight lies between $\exp(nf_{\tvec}(\rv/n)\pm A_d\sqrt n)$, using the two choices of sign for the endpoints. There are at most $(n+1)^d$ types. For every $\av\in\Delta_S$ one may choose supported types by rounding $n\av$ to nonnegative integers of sum $n$, with coordinate errors at most one. The maximum of the logarithms divided by $n$ thus tends to the right side by continuity. The polynomial factor from the number of terms has no effect on the limit.

For polygons take even lengths $n=2m$ with $m\ge2$ and $|S|\ge2$. Round $m\av$ to a vector of sum $m$ as before. If only one axis is used, move one unit to another member of $S$. Doubling gives admissible types whose frequencies approximate $\av$ even when $\av$ is a vertex. The proof using \eqref{localpoly} now gives
\begin{equation}\label{polyvar}
             \lim_{\substack{n\to\infty\\ n\text{ even}}}
                        P_n(\tvec)^{1/n}=\mu(\tvec).
\end{equation}
For fixed positive weights on $S$ the error in the logarithmic rate here is $O_{d,\tvec}(n^{-1/2})$. In fact the rounding changes $\av$ by at most $O_d(1/n)$ in $\ell^1$, so \eqref{mod} controls the entropy change, and the linear term changes by $O_d(\max_{i\in S}|\log t_i|/n)$. The use of $\max_i t_i$ in \eqref{bmono} was what allowed a uniform estimate for the product as axes disappear.

For $\lv\in\R^d$ use the notation $e^{\lv}=(e^{\lambda_i})_i$. There is also an inverse formula
\begin{equation}\label{inverse}
           h(\av)=\inf_{\lv\in\R^d}
                  \big(\log\mu(e^{\lv})-\lv\cdot\av\big).
\end{equation}
Equation~\eqref{var} gives one inequality. For the other, strictly separate the point $(\av,h(\av)+\eps)$ from the closed convex hypograph of $h$. In a functional taking its larger value at that point, the coefficient of the final coordinate is nonnegative by downward closure. It cannot vanish, since the hypograph contains $(\av,h(\av))$. Normalize it to one and write the other coefficients as $\lv$. The resulting inequality in \eqref{var} places the infimum at most $\eps$ above $h(\av)$. This works for boundary frequencies without assuming existence of a finite minimizing $\lv$.

\subsection{Every active axis carries a positive frequency}

If $i\in S$ and $|S|\ge2$, let $\tvec^{(-i)}$ be obtained by setting $t_i=0$. Put $\mu_-=\mu(\tvec^{(-i)})$. There is a useful direct inequality
\begin{equation}\label{positive}
                         \mu(\tvec)\ge \mu_-+t_i.
\end{equation}
Indeed, in a walk with no steps on axis $i$, insert $a$ positive steps along $i$ in any $a$ positions in the enlarged word of length $n$. The projection onto the other axes is the original path with repetitions only during runs of inserted steps. Each repetition during a run has a different $i$th coordinate. This is a self-avoiding walk, and both the insertion positions and the input are recovered from its steps. Consequently
\[
 C_n(\tvec)\ge\sum_{a=0}^n\binom na t_i^a C_{n-a}(\tvec^{(-i)})
                \ge(\mu_-+t_i)^n .
\]
This proves \eqref{positive}. Together with \eqref{var}, it implies that every maximizer is in the relative interior of $\Delta_S$.

We can quantify this last assertion. For a maximizer $\av$ and $u=\alpha_i$,
\begin{equation}\label{lowfreq}
 \log(1+t_i/\mu_-)
       \le H_2(u)+u\log(2t_i/\mu_-)+4d\sqrt{u(1-u)} .
\end{equation}
Take a sequence of supported types tending in frequency to $\av$ and delete all $a$ steps on axis $i$ in each. In Lemma~\ref{delete} there are then only $2^a$ sign choices instead of $(2d)^a$. Multiply by the weight of the type. The remaining corner term with its weight is bounded by $U_{n-a}(\tvec^{(-i)})\le\mu_-^{n-a}$ by \eqref{two}. Taking normalized logarithms and using \eqref{localwalk} gives
\[
 \log\mu(\tvec)\le(1-u)\log\mu_-+u\log(2t_i)
                    +H_2(u)+4d\sqrt{u(1-u)} .
\]
Subtract $\log\mu_-$ and use \eqref{positive}. In particular \eqref{lowfreq} excludes an explicit neighborhood of the face $\alpha_i=0$ for fixed weights.

\subsection{The law of the type}

At length $n$ choose a walk with probability proportional to its weight, and let $X_n$ be its type divided by $n$. For $|S|\ge2$ one can instead sample a polygon class with probability proportional to its weight at even lengths $n\ge4$. In both cases define
\[
 I_{\tvec}(\av)=
 \begin{cases}
   \log\mu(\tvec)-f_{\tvec}(\av),& \av\in\Delta_S,\\
   +\infty,&\av\notin\Delta_S .
 \end{cases}
\]

\begin{cor}\label{ldp}
For either ensemble and every relatively closed $D\subseteq\Delta_d$ and relatively open $O\subseteq\Delta_d$,
\begin{align*}
 \limsup_{n\to\infty}\frac1n\log\Pr(X_n\in D)
     &\le-\inf_{D}I_{\tvec},\\
 \liminf_{n\to\infty}\frac1n\log\Pr(X_n\in O)
     &\ge-\inf_{O}I_{\tvec} .
\end{align*}
For polygons both limits run through even lengths. Use $\log0=-\infty$ and $\inf\varnothing=+\infty$.
\end{cor}
\begin{proof}
The log probability of any supported feasible type $\rv$ is
\[
                   -nI_{\tvec}(\rv/n)+O_{d,\tvec}(\sqrt n)
\]
by \eqref{two}, \eqref{localwalk}, \eqref{localpoly} and the estimate following \eqref{polyvar}. For the upper bound sum over at most $(n+1)^d$ types. For the lower bound fix any point of $O\cap\Delta_S$ and approximate it at each length by a feasible type using the rounding above. Eventually these types belong to $O$. Apply the single-type estimate and continuity on the face, then optimize over the point.
\end{proof}

In particular, outside any relatively open neighborhood of the maximizing set the probability tends to zero exponentially, by compactness. These arguments do not show that the maximizing set is a singleton. For equal weights permutation symmetry and concavity put the equal frequency at a maximum, which suffices for the last refinement.

\section{Equal weights and adaptive precision}\label{sec:adaptive}
\sectionmark{Equal weights}

We now take unit weights in $\Z^d$. The little-oh bounds of this section concern fixed $d$. They are independent of the explicit tail estimate in Theorem~\ref{main}. Our one additional probabilistic input is the sub-ballisticity theorem of Duminil-Copin and Hammond \cite[Theorem 1.1]{DCH}. For every $v>0$ there is a constant $c(v,d)>0$ such that the fraction of walks of length $n$ with endpoint at Euclidean distance at least $vn$ is at most $\exp(-c(v,d)n)$ for sufficiently large $n$. The theorem in \cite{DCH} also controls the maximum displacement along the walk. The use of sub-ballisticity to refine the loss in the Hammersley--Welsh bound appears in Hutchcroft \cite{Hutch}. We need the loss specifically for the corner images.

\subsection{Small displacement of the unfolded image}

\begin{lem}\label{small}
For unit weights,
\[
 \log\frac{C_n(\one)}{U_n(\one)}=o_d(\sqrt n).
\]
In particular both $\log C_n(\one)$ and $\log U_n(\one)$ equal $n\log\mu_d+o_d(\sqrt n)$.
\end{lem}
\begin{proof}
Fix $v>0$. Divide the inputs of Lemma~\ref{fold} according to whether their \emph{output} has any final coordinate at least $vn$. The number of possible outputs in this group is at most $C_n(\one)\exp(-c(v,d)n)$ by \cite{DCH}, since the outputs are themselves walks of length $n$. Counting preimages by the first bound in Lemma~\ref{fold}, this group of inputs has size at most
\[
                   C_n(\one)\exp(4d\sqrt n-c(v,d)n).
\]
In the other group every image has at most $\exp(4d\sqrt{vn})$ preimages by the endpoint bound. Thus for large $n$
\[
             C_n(\one)\big(1-e^{4d\sqrt n-c(v,d)n}\big)
                    \le U_n(\one)e^{4d\sqrt{vn}} .
\]
Take logarithms, divide by $\sqrt n$ and take the upper limit. The resulting bound $4d\sqrt v$ holds for every $v>0$. The last assertion now follows from \eqref{two}.
\end{proof}

The distinction between the input and output matters here. Small displacement of a walk alone places no comparable bound on the distance added by unfolding it. The exponentially small fraction of large-displacement images absorbs the full worst-case multiplicity.

\subsection{Balanced types}

By \eqref{var} and symmetry,
\[
                 h(\one/d)=\log\mu_d.
\]
For a direct count at this type, choose a maximizing coefficient $U_{\rv}$ among the types of size $k$. Then
\[
                 U_{\rv}\ge (k+1)^{-d}U_k(\one).
\]
Apply all $d$ cyclic coordinate permutations to the class of walks of this type. Concatenate one independently chosen member of each permuted class in order. Every axis count is now precisely $k$, and the known lengths make the map injective. Therefore
\begin{equation}\label{balanced}
                 U_{k\one}\ge (k+1)^{-d^2}U_k(\one)^d .
\end{equation}
This lower bound and $U_{k\one}\le C_{k\one}\le C_{dk}(\one)$ yield
\[
       \log U_{k\one}=dk\log\mu_d+o_d(\sqrt k),
       \qquad \log C_{k\one}=dk\log\mu_d+o_d(\sqrt k)
\]
by Lemma~\ref{small}.

For a polygon of type $2k\one$, let $l=\lfloor(k-1)/2\rfloor$. Starting from corner walks of type $l\one$ with a common endpoint, the four-copy construction gives type $4l\one+2e_1+2e_2$. The deficits in the other coordinates, and any deficits in the first two, are nonnegative even numbers at most four. Apply Lemma~\ref{bump} as many times as needed. The same counting as in \eqref{frompieces} yields
\[
                     P_{2k\one}\ge
                    \frac{U_{l\one}^4}{4(dl+1)^{4d+1}} .
\]
Since $2k-4l$ is bounded, this lower bound and $P_{2k\one}\le C_{2k\one}$ prove the last part of Theorem~\ref{entropy}.

The balanced types also give a second positive product for $\mu_d$ with no polygon join. Put $T_k=U_{k\one}$. By \eqref{super}, $T_{2k}\ge T_k^2$, and $T_1=d!$ since each axis is used exactly once with positive sign. Hence
\[
           \mu_d=(d!)^{1/d}
           \prod_{j\ge0}\left(\frac{T_{2^{j+1}}}{T_{2^j}^2}
                        \right)^{1/(d\,2^{j+1})}.
\]
To get an explicit error, combine \eqref{balanced} with \eqref{two} to find
\[
              0\le \log\mu_d-\frac{\log T_k}{dk}
                 \le\frac{4d}{\sqrt k}+\frac{d\log(k+1)}k .
\]
The little-oh estimate strengthens the asymptotic order without specifying a threshold.

\subsection{Stopping by comparison}

We give a precision bound that requires no effective estimate on the constant in the sub-ballisticity theorem.

\begin{prop}\label{adaptive}
For fixed $d\ge2$ and dyadic tolerance $\eps=2^{-j}$, one can specify a rational interval of length at most $\eps$ containing $\mu_d$ in
\[
             \exp\big(o_d(\eps^{-2(1-1/d)})\big)
\]
bit operations as $j\to\infty$, with polynomial space in $1/\eps$.
\end{prop}
\begin{proof}
At lengths $n=1,2,4,\ldots$ take the two bounds
\[
                    U_n(\one)^{1/n},\qquad C_n(\one)^{1/n}
\]
in \eqref{two}. Enclose them outwards by rounding the lower endpoint down and the upper endpoint up on the grid of mesh $\eps/8$. These comparisons require only integer powers and bisection within $[0,2d]$. Stop when the rounded interval has length at most $\eps$.

The unrounded width is $O_d(1/\sqrt n)$ by \eqref{two}, since both endpoints are bounded by $2d$. Thus the stopping length is $O_d(\eps^{-2})$. By Lemma~\ref{small} the width is actually $o_d(1/\sqrt n)$. Fix $\eta>0$. The first power of two above $\eta\eps^{-2}$ is at most $2\eta\eps^{-2}$. At that length the unrounded width is less than $\eps/2$ for all sufficiently small $\eps$ at fixed $\eta$. Even with rounding the test must then have stopped. Since $\eta$ is arbitrary, the last length is $o_d(\eps^{-2})$.

Theorem~\ref{enum} applies to both integer sums, using the endpoint boxes for the corner walks. The number of trials is logarithmic in $1/\eps$ and the root comparisons at each trial have polynomial cost in $n$ and $j$. This gives the stated time and space bounds.
\end{proof}

In dimension three one can use the polygon series itself in this stopping rule. At lengths $m=4(n+1)$, using the largest endpoint class in \eqref{four} and Lemma~\ref{small} gives
\[
                  \log P_m(\one)\ge m\log\mu_3-o(\sqrt m).
\]
Here the cost of choosing an endpoint is $O(\log m)$ and the four inserted edges change the main term by a constant. Together with \eqref{bmono} and Lemma~\ref{small}, this shows that $B_m(\one)$ and $C_m(\one)^{1/m}$ enclose $\mu_3$ with width $o(1/\sqrt m)$ on the doubling sequence beginning at four. Thus the same stopping proof goes through with the lower endpoints of \eqref{product}.

\section{Scope of the formulas}
\sectionmark{Scope}

The product and series use connectivity through the finite determinant \eqref{pdef}. Their terms can be specified before deciding how to evaluate that determinant sum. The enumeration theorem supplies a cost bound, and the two comparisons with open walks give independent ways of controlling truncation. None of the asymptotic improvements used to justify early stopping is needed for the numerical constants in \eqref{series}.

The order $\sqrt n$ in the uniform logarithmic type estimates includes the costs of unfolding a bounded number of fragments and reconciling parity in a polygon. At the equal type the symmetry argument avoids these losses at leading order. The results do not settle the sharper subexponential corrections for the simple cubic lattice or the arithmetic nature of its connective constant.

\section*{Methodology}

OpenAI Codex, using GPT-6, developed the arguments under human direction, reviewed the earlier proof, searched the literature and prepared this manuscript. A separate AI review examined the fixed-type, polygon and stopping arguments. The proofs use no numerical evidence. No independent human review or formal verification is claimed.

\end{document}